\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=16.3cm,textheight=25.5cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Central heat kernels on manifolds without a dominant end},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Heat kernel, manifolds with ends, resolvent, volume doubling, Poincaré inequality}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Central heat kernels without a dominant end]{Central heat kernels on manifolds without a dominant end}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\subjclass[2020]{Primary 58J35; Secondary 35K08, 53C21, 31C12}
\keywords{Heat kernel, manifolds with ends, resolvent, volume doubling, Poincar\'e inequality}
\begin{document}
\begin{abstract}
We establish matching two-sided estimates for the central heat kernel on complete manifolds with finitely many ends whose models satisfy volume doubling and a scale-invariant Poincar\'e inequality, without any dominant-end or relative annular connectivity hypothesis. The resulting bound is the ratio of the square of the minimum integrated reciprocal volume to the minimum volume weighted by the square of that integral, with the minima taken independently at every scale; the same rate describes the low-frequency spectral mass of a nonzero compactly supported nonnegative source.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
For a complete model with volume doubling and a scale-invariant quadratic Poincar\'e inequality, two-sided Gaussian heat-kernel estimates relate diffusion at time $t$ to the volume at distance $\sqrt t$. On a connected sum, the behavior at a point in the compact joining region can depend on several competing volume functions, because a path may enter different ends before returning. Grigor'yan and Saloff-Coste \cite{GSends} developed two-sided estimates for nonparabolic manifolds with ends. The subsequent parabolic theory of Grigor'yan, Ishiwata and Saloff-Coste \cite{GISpar} found central estimates governed by the largest volume growth in the regimes covered by their hypotheses. When different ends have comparable volumes at some radii but not at others, volume alone does not encode the resistance of escape from the core. This motivates a scale-dependent description in terms of both volume growth and integrated reciprocal volume.

Grigor'yan, Ishiwata and Saloff-Coste \cite{GIS} ask whether a two-sided central heat kernel estimate persists without imposing an order-dominant end. Their Theorem~2.17 gives the nonparabolic case subject to their hypotheses; Theorem~2.21 gives the parabolic estimate with regular or subcritical volume growth and a dominant-end condition where required. Conjecture~2.24, equation~(2.25), proposes a formula using two independently chosen minima. We prove this formula for finite connected sums of doubling Poincar\'e models, with no annular connectivity condition. The two minima in the estimate may be realized by different ends at the same radius. This is the feature needed when there is no uniform ordering of the ends. In addition to the central on-diagonal formula, we identify the order of the spectral mass near frequency zero for each fixed nonzero nonnegative compactly supported source. A two-scale comparison of positive shifted resolvents isolates the large-time heat kernel.

Let $M$ be a smooth complete connected weighted manifold, obtained outside a compact connected core $K$ by finitely many ends $E_i$, $1\le i\le k$, each weighted-isometric to the complement of a compact set $K_i$ in a smooth complete connected noncompact model $M_i$ of the same dimension $n\ge1$. As in the definition of connected sums in \cite{GIS}, the exterior model is the corresponding end. Write $o\in K$, $o_i\in K_i$, and
\[
 V_i(r)=\mu_i(B_i(o_i,r)),\qquad
 h_i(r)=1+\left(\int_1^r\frac{s}{V_i(s)}\,ds\right)_+ .
\]
Each model is assumed to satisfy volume doubling and a uniform scale-invariant $L^2$ Poincar\'e inequality; the latter may use the gradient integral over a fixed enlarged ball. With $r=\sqrt t$, set
\[
 m(t)=\min_i h_i(r),\qquad
 F(t)=\frac{m(t)^2}{\min_i V_i(r)h_i(r)^2}.
\]
The minimizing indices may vary with the scale. Denote the nonnegative weighted Laplacian on $M$ by $L$, its Friedrichs energy by $\mathcal E(v)=\int_M|dv|^2\,d\mu$, and the minimal heat kernel by $p(t,x,y)$.
\begin{theorem}\label{thm:main}
Under these hypotheses there are constants $0<c\le C<\infty$ depending on the fixed manifold and models such that
\[
 cF(t)\le p(t,o,o)\le CF(t)\qquad(t>0).
\]
In particular the conclusion of \cite[Conjecture~2.24]{GIS} holds without relative annular connectivity.
\end{theorem}
\begin{corollary}\label{cor:spec}
For every nonzero nonnegative smooth compactly supported $f$, let $\omega_f(S)=\|\Pi(S)f\|_2^2$, where $\Pi$ is the spectral measure of $L$. Then
\[
 \omega_f([0,1/t])\asymp_f F(t)
\]
for sufficiently large $t$.
\end{corollary}

By the model assumptions, the heat kernel on $M_i$ satisfies the two-sided Gaussian bound, as recalled in \cite[Theorem~2.3]{GIS}. This Gaussian estimate is applied to the individual models $M_i$. All compact-region local estimates below take place in finitely many fixed smooth coordinates.

Section~\ref{sec:geom} establishes volume and resistance comparisons and a core-to-end energy estimate. Sections~\ref{sec:core-res} and~\ref{sec:ext-res} estimate the shifted resolvent on the compact core and in the exterior ends. Section~\ref{sec:single} proves the single-time heat estimate by absorption and subtraction; Section~\ref{sec:pointwise} deduces the pointwise and spectral conclusions.

\section{Geometric estimates with core averages}\label{sec:geom}
Throughout the large-time estimates, positive constants may depend on the fixed manifold, models, finite number of ends, and a fixed source, but are independent of time unless otherwise specified. For $r\ge2$,
\[
 h_i(r)\ge c\frac{r^2}{V_i(r)}
\]
by restricting its integral to $[r/2,r]$. Hence $h_i(2r)\le h_i(r)+Cr^2/V_i(r)\le Ch_i(r)$. Together with model doubling this shows that $V_i$ and $h_i$ are comparable at any fixed radius ratio, with constants uniform over the finite list of ends. Iterating the ratio-two inequalities shows that for $a>0$, the ratios at $ar$ and $r$ are bounded above and below by fixed powers of $\max(a,a^{-1})$ whenever both radii are at least two. Minima and products preserve these bounds. Thus $F(ct)\asymp_c F(t)$ for fixed $c>0$ at large $t$, with polynomial dependence on the time ratio.

We prove the estimates for any fixed nonnegative smooth compactly supported probability density $f$ on $M$; enlarge the compact core in the estimates to contain its support. For large $R$, choose a unit-speed geodesic ray $\xi_i$ from $o_i$ in each model and let $P_{i,R}$ be the ball centered at $\xi_i(\rho R)$ of radius $\eta\rho R$, where $0<\rho<1/8$ and $\eta>0$ are small fixed constants. For large $R$ these are contained in the corresponding ends and in $B_M(o,R)$. Indeed, if $x\in E_i$, then
\begin{equation}\label{eq:dist}
 |d_M(o,x)-d_i(o_i,x)|\le C_K.
\end{equation}
To verify this, the distance of $x$ to the removed compact set is determined by the intrinsic distance to the boundary in the open exterior. A shortest path to the compact set stays in the exterior until it first reaches the boundary, so the exterior isometry preserves this distance. Each of the distances to the corresponding reference point differs from that boundary distance by at most a fixed compact-region diameter (or a uniform bound on the boundary-to-basepoint distance). The ray exists by completeness and noncompactness. Doubling and fixed-radius comparison give $\mu(P_{i,R})\asymp V_i(R)$.

\begin{lemma}\label{lem:geometry}
Write $a_i(v)=\mu(P_{i,R})^{-1}\int_{P_{i,R}}v$. For every form-domain $v$ and all sufficiently large $R$,
\begin{align}
 |\langle f,v\rangle-a_i(v)|^2&\le C h_i(R)\mathcal E(v),\label{eq:diffmean}\\
 \int_{B_M(o,R)}|v|^2\,d\mu
 &\le C_0\left(\sum_i V_i(R)|a_i(v)|^2+R^2\mathcal E(v)\right).
 \label{eq:mass}
\end{align}
The constants are independent of $R$.
\end{lemma}
\begin{proof}
Prove first for smooth compactly supported $v$. Choose a fixed connected compact smooth coordinate domain containing $K$ and the support of $f$, and let $a_0$ be its volume average. Fixed-domain Poincar\'e and Cauchy--Schwarz bound $|\langle f,v\rangle-a_0|^2$ by $C\mathcal E(v)$. Extend $v$ to a function $v_i=a_0+\chi_i(v-a_0)$ on all of $M_i$, with $\chi_i$ a cutoff zero near the removed compact set and one farther out. Define $v_i=a_0$ inside the removed set. Enlarge the fixed domain to include all transition regions. The product rule and its Poincar\'e bound give $\int_{M_i}|dv_i|^2\le C\mathcal E(v)$.

For $u$ and $s$ with $s\le u\le2s$, join ray points at radii $s,u$ by a bounded number of small balls of radii comparable to $\eta s$. Choose the distances between consecutive centers at most $\eta s/2$ so consecutive balls fit in one slightly larger ball of radius at most $4\eta s$. If the Poincar\'e enlargement is by $\kappa$, choose $\eta<1/(100\kappa)$; the enlarged balls lie in $s/2<d_i<3s$. For each pair, subtract the average on the containing ball, use Jensen and the Poincar\'e estimate, and use doubling to compare all their volumes with $V_i(s)$. Summing the fixed number of comparisons bounds the difference of endpoint averages by
\[
 C\left(\frac{s^2}{V_i(s)}\right)^{1/2}
 \left(\int_{s/2<d_i<3s}|dv_i|^2\,d\mu_i\right)^{1/2}.
\]
Starting from a fixed large ray radius and doubling up to $\rho R$ (the last interval may be shorter), the enlarged annuli have bounded multiplicity. The initial mean differs from $a_0$ by $C\mathcal E(v)^{1/2}$ through fixed-domain estimates. Cauchy--Schwarz in the dyadic sum, and the comparison of $\sum s^2/V_i(s)$ with $h_i(R)$ by doubling on each radial interval, give $|a_i(v)-a_0|^2\le C h_i(R)\mathcal E(v)$. This proves \eqref{eq:diffmean}.

For the mass estimate we may use global energy. By \eqref{eq:dist}, the model part of $B_M(o,R)$ lies in $B_i(o_i,2R)$ for large $R$. Apply model Poincar\'e there to $v_i$, and replace the reference mean by its mean on $P_{i,R}$: the latter occupies a fixed positive proportion of the larger ball, so Jensen bounds the squared difference of means by the normalized mean oscillation in the larger ball. This gives $\int_{B_i(o_i,2R)}|v_i-a_i|^2\le CR^2\mathcal E(v)$. The difference between $v$ and this extension on the original exterior is confined to a fixed compact region and costs $C\mathcal E(v)$. Therefore its mass on the exterior portion of the ball is at most $C(V_i(R)|a_i|^2+R^2\mathcal E(v))$. On the compact core the mass is bounded by $C(|a_0|^2+\mathcal E(v))$; use $|a_0-a_i|^2\le C h_i(R)\mathcal E(v)$ and $h_i(R)\le CR^2$ since $V_i(s)\ge V_i(1)$ for $s\ge1$. Because $V_i(R)$ is bounded below, the $|a_i|^2$ term is absorbed. Summing proves \eqref{eq:mass}. Form-domain approximation by compactly supported smooth functions gives both estimates in the general case; averages converge by local $L^2$ convergence.
\end{proof}

\section{The magnitude of a core resolvent}\label{sec:core-res}
We use Lemma~\ref{lem:geometry} to estimate the resolvent on the compact core. Set
\[
 U_t=(L+t^{-1})^{-1}f,\quad
 A_t=\langle f,U_t\rangle,\quad
 \mathcal E_t(v)=\mathcal E(v)+t^{-1}\|v\|_2^2.
\]
\begin{proposition}\label{prop:core}
For sufficiently large $t$, $A_t\asymp m(t)$. On any fixed compact set containing the source support, $U_t(x)\asymp A_t$ uniformly.
\end{proposition}
\begin{proof}
By the spectral theorem or the energy representation for the positive shifted resolvent,
\[
 A_t=\sup_{v\ne0}\frac{|\langle f,v\rangle|^2}{\mathcal E_t(v)}.
\]
For the upper bound use Lemma~\ref{lem:geometry} at $R=r=\sqrt t$. Jensen on $P_{i,r}$ gives $|a_i|^2\le C V_i(r)^{-1}\|v\|_2^2$. Combining with \eqref{eq:diffmean},
\[
 |\langle f,v\rangle|^2\le C\big(h_i(r)+t/V_i(r)\big)\mathcal E_t(v)
 \le C h_i(r)\mathcal E_t(v).
\]
Take the minimum over $i$.

For the reverse bound construct a trial function identically one on the core and source support, and radial in each model farther out. Let $s_j=2^js_0$, with a fixed large starting radius $s_0$ and all $j\ge0$ with $2s_j\le r/8$. On each interval $[s_j,2s_j]$ in end $i$, decrease linearly in model distance by
\[
 \frac{s_j^2/V_i(s_j)}{\sum_{2s_l\le r/8}s_l^2/V_i(s_l)}.
\]
Before the first interval the value is one and after the last zero; thus the function is continuous, Lipschitz and supported in $B_M(o,r)$ for large $r$ by \eqref{eq:dist}. The denominator is comparable to $h_i(r)$: compare each dyadic weight with the corresponding integral of $s/V_i(s)$, and use fixed-ratio comparison at the last interval and a fixed first contribution to absorb the bounded initial part. In that interval the energy is at most the square of the decrease times $CV_i(s_j)/s_j^2$. Summing gives at most $C/h_i(r)$ on the end. The core energy is zero, so the global energy is at most $C\sum_i1/h_i(r)\le C/m(t)$. Choose a fixed $b$ large so that all balls $P_{i,br}$ lie outside the support; their averages are zero. Lemma~\ref{lem:geometry} at radius $br$ gives $\|v\|_2^2\le C r^2\mathcal E(v)$ because the support is in that ball. Consequently $\mathcal E_t(v)\le C/m(t)$, and $\langle f,v\rangle=1$. Lipschitz compactly supported trials belong to the form domain. We have proved
\begin{equation}\label{eq:At}
 A_t\asymp m(t).
\end{equation}

For any fixed compact set $C$ containing the support of $f$ (and enlarged when needed), one also has $U_t(x)\asymp A_t$ uniformly for $x\in C$ at large $t$. To see this, set $u_s=e^{-sL}f$. A finite local parabolic Harnack chain in a fixed connected smooth neighborhood gives $u_s(x)\le C_1u_{s+\tau}(y)$ for all $x,y\in C$ and $s\ge s_0$, for fixed $s_0,\tau>0$. Integrating against $e^{-s/t}$ yields comparability of the tail integrals with constants uniform for large $t$. The omitted early integral is at most $s_0\|f\|_\infty$ by sub-Markov contraction. The tail is bounded below by a fixed positive quantity for each $x$ uniformly on $C$: strict positivity and continuity on a fixed positive compact time interval give this. Hence the full resolvent values are comparable, and averaging against $f$ of integral one gives the asserted comparison with $A_t$.
\end{proof}

\section{Positive resolvents in the exterior}\label{sec:ext-res}
For each model choose a fixed smooth nonnegative compactly supported probability source $f_i$ near $o_i$, and write $G_{i,t}=(L_i+t^{-1})^{-1}f_i$. Take a fixed smooth compact domain containing the removed set, the model source, and the entire part of the end meeting the global source. Let its exterior be $D_i$. \begin{lemma}\label{lem:ext}
For sufficiently large $t$ and $x\in D_i$,
\begin{equation}\label{eq:ext}
 U_t(x)\asymp \frac{m(t)}{h_i(r)}G_{i,t}(x).
\end{equation}
For fixed $0<a<b$ and sufficiently large $t$, writing $d_i=d_i(o_i,x)$, we have
\begin{align}
 G_{i,t}(x)&\le C_a\frac{t}{V_i(r)}e^{-c d_i/r}\quad(d_i\ge ar),\notag\\
 G_{i,t}(x)&\ge c_{a,b}\frac{t}{V_i(r)}\quad(ar\le d_i\le br).
 \label{eq:model}
\end{align}
\end{lemma}
\begin{proof}
On the boundary of $D_i$, the model Gaussian estimate implies
\[
 G_{i,t}\asymp h_i(\sqrt t).
\]
Indeed, bounded small times cost a constant by the supremum bound of the source, while fixed positive times give a positive constant uniformly on the compact boundary. For $s$ larger than a fixed constant, the distances from the boundary to the source are bounded and the model volume at the source is comparable to $V_i(\sqrt s)$. The integral from a fixed time to $t$ is thus comparable to $\int_1^t ds/V_i(\sqrt s)$, and by monotonicity of volume the remaining exponential tail costs at most $Ct/V_i(\sqrt t)\le C h_i(\sqrt t)$. These estimates together give the comparison, even if the integral defining $h_i$ stays bounded.

In $D_i$, the two functions $U_t,G_{i,t}$ solve the same homogeneous shifted equation under the exterior isometry. By \eqref{eq:At} and the compact comparison, suitable fixed positive multiples of $m(t)G_{i,t}/h_i(r)$ bound $U_t$ above and below on its boundary. For the upper comparison, set $w=(U_t-Cm(t)G_{i,t}/h_i(r))_+$ with the boundary comparison constant $C$. Both resolvents lie in $H^1(D_i)$ under the exterior isometry; hence $w\in H^1(D_i)$ and its trace on the compact smooth boundary is zero. Let $\eta_R$ be a Lipschitz distance cutoff equal to one on the ball of radius $R$, vanishing beyond $2R$, and satisfying $|d\eta_R|\le 2/R$. The functions $\eta_Rw$ have compact support and zero trace and therefore belong to $H^1_0(D_i)$ by the smooth-boundary trace characterization on bounded domains. Moreover, $\eta_R w\to w$ in $H^1(D_i)$: the tails of $w,dw$ tend to zero in $L^2$, and $\|w\,d\eta_R\|_2\le2\|w\|_2/R$. Testing the homogeneous shifted equation for the difference with $\eta_R w$ and passing to the limit by continuity of the energy pairing gives
\[
 \int_{D_i}(|dw|^2+t^{-1}w^2)\,d\mu_i=0.
\]
Thus $w=0$. Interchanging the roles of the two compared functions with the lower boundary constant proves \eqref{eq:ext}.

For the upper bound, by symmetry write the model Gaussian estimate with source point as the volume center. Its distance to $o_i$ is bounded, and doubling compares the volumes at source and $o_i$ for $s\ge1$, and for $s<1$ yields a polynomial prefactor relative to $V_i(r)$ by doubling including the fixed source displacement. The source-to-observation distance is at least $d_i/2$ when $t$ is large. With $s=tv$, the integral normalized by $t/V_i(r)$ is thus at most
\[
 C\int_0^\infty e^{-v}\max(1,v^{-D})e^{-c(d_i/r)^2/v}\,dv .
\]
Here use doubling at the source point first from $\sqrt s$ to $r$ and then at scale $r$ to move the center to $o_i$. Choose $D$ at least the resulting doubling exponent. Reserve half of both exponential terms for integrability, using $d_i/r\ge a$, and the other half for the inequality $v+c(d_i/r)^2/v\ge 2\sqrt c\,d_i/r$. This proves the upper bound in \eqref{eq:model}. The lower estimate follows by integrating the lower Gaussian estimate over $t\le s\le2t$, where the exponential is bounded below and all the reference volumes are comparable.
\end{proof}

Define
\[
 B_i(t)=\frac{m(t)}{V_i(r)h_i(r)},\qquad
 F(t)=\max_i V_i(r)B_i(t)^2=\frac{m(t)^2}{\min_i V_i(r)h_i(r)^2}.
\]
Equations \eqref{eq:ext}--\eqref{eq:model} say that $U_t/t$ has magnitude comparable to $B_i(t)$ on each fixed-ratio annulus, and has an exponential upper bound farther out.

\section{A single-time heat estimate}\label{sec:single}
We pass from the resolvent estimates to the single-time bound for $N(t)=\|e^{-tL}f\|_2^2$.
\begin{lemma}\label{lem:upper}
For all sufficiently large $t$, $N(t)\le CF(t)$.
\end{lemma}
\begin{proof}

Fix $\delta>0$ and define $D_t^\delta=M\setminus B_M(o,\delta r)$. For sufficiently large $t$ this region lies in the exterior domains, and on each end it is contained in $d_i\ge\delta r/2$ by \eqref{eq:dist}. Decompose these model exterior regions into a fixed-ratio inner annulus and dyadic farther annuli. Doubling bounds the volume of the latter by $C_\delta 2^{jD}V_i(r)$, and the exponential decay in \eqref{eq:model} ensures that $\sum_{j\ge0}2^{jD}e^{-c2^j\delta}<\infty$. Hence
\begin{equation}\label{eq:observation}
 t^{-2}\|1_{D_t^\delta}U_t\|_2^2
 \le C_\delta\sum_i V_i(r)B_i(t)^2\le C_\delta' F(t).
\end{equation}

Let $\epsilon>0$ be small and choose $\ell>0$ such that $C_0\ell^2\le\epsilon$, where $C_0$ is from \eqref{eq:mass}. At radius $R=\ell r$, all averaging balls $P_{i,R}$ are outside $B(o,\delta r)$ if $\delta>0$ is sufficiently small relative to $\rho\ell$. Jensen controls $V_i(R)|a_i|^2$ by a constant times the squared norm on the corresponding ball, and these balls belong to disjoint ends. Add the integral on the complement of $B(o,R)$, which is also contained in $D_t^\delta$. Thus
\begin{equation}\label{eq:absorb}
 \|v\|_2^2\le C_\epsilon\|1_{D_t^\delta}v\|_2^2
                     +\epsilon t\mathcal E(v).
\end{equation}

Write $w_t=(2/t)\int_{t/2}^t e^{-sL}f\,ds$. By positivity and the Laplace integral defining $U_t$,
\[
 0\le w_t\le 2eU_t/t.
\]
At spectral value $\lambda\ge0$, the multiplier of $w_t$ is between $e^{-t\lambda}$ and $e^{-t\lambda/2}$. Hence
\[
 N(t)\le\|w_t\|_2^2,\qquad
 t\mathcal E(w_t)\le\int t\lambda e^{-t\lambda}\,d\omega_f(\lambda)
 \le N(t/4),
\]
where the last inequality is $x e^{-x/2}\le2/e<1$. Apply \eqref{eq:absorb} to $w_t$ using \eqref{eq:observation}; we obtain
\[
 N(t)\le C_\epsilon F(t)+\epsilon N(t/4).
\]
Since $F(t/4)\le D F(t)$ for large $t$ and a fixed $D$, choose $\epsilon D\le1/2$. Divide by $F(t)$ and iterate until $t/4^j$ lies in a fixed compact starting interval. There $N$ is bounded by $\|f\|_2^2$, while $F$ is strictly positive and continuous, so the geometric iteration proves $N(t)\le CF(t)$.
\end{proof}
\begin{lemma}\label{lem:lower}
For all sufficiently large $t$, $N(t)\ge cF(t)$.
\end{lemma}
\begin{proof}

For the reverse bound use the annulus $r\le d_i\le2r$ in each model. It has volume at least $cV_i(r)$, since it contains the ball of radius $r/4$ around the ray point at radius $3r/2$. The previous estimates give
\[
 U_t\ge ctB_i(t),\qquad
 U_{\sigma t}\le C\sigma t B_i(\sigma t)e^{-c/\sqrt\sigma}
 \le C'\sigma^{-D'}e^{-c/\sqrt\sigma}tB_i(t)\]
for $0<\sigma<1$, using the polynomial scale-ratio bounds for $B_i$. Here the constants in \eqref{eq:model} may be chosen for $a=1$, and only the condition that $\sigma t$ is sufficiently large remains. Fix $\sigma$ small enough that on all these annuli $3U_{\sigma t}\le U_t/2$, then take $t$ large enough. Taking the annulus of an index attaining the maximum in $F(t)$ gives
\[
 t^{-2}\|(U_t-3U_{\sigma t})_+\|_2^2\ge cF(t).
\]
For $0\le s\le\sigma t$ we have $e^{-s/t}\le e\,e^{-s/(\sigma t)}\le3e^{-s/(\sigma t)}$. Since $u_s=e^{-sL}f\ge0$, the positive part is pointwise bounded by the remaining late-time integral:
\[
 0\le(U_t-3U_{\sigma t})_+
 \le\int_{\sigma t}^\infty e^{-s/t}u_s\,ds.
\]
Its $L^2$ norm is at most $t\|u_{\sigma t}\|_2$ by spectral contraction from time $\sigma t$. Therefore $N(\sigma t)\ge cF(t)$, and replacing the time argument using fixed-ratio comparability gives $N(t)\ge c'F(t)$. \end{proof}
Combining Lemmas~\ref{lem:upper} and~\ref{lem:lower}, we obtain
\begin{equation}\label{eq:heat}
 \langle f,e^{-2tL}f\rangle=N(t)\asymp F(t)
 \qquad(t\text{ large}).
\end{equation}

\section{Pointwise central heat kernel and spectral mass}\label{sec:pointwise}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $C$ be a fixed compact connected region containing $o$ and the source support. Apply local parabolic Harnack chains in each variable of the symmetric heat kernel, over fixed time shifts. This gives a fixed $\tau'>0$ such that for sufficiently large $s$ and $x,y\in C$,
\[
 p(s-\tau',x,y)\le C p(s,o,o)
       \le C' p(s+\tau',x,y).
\]
The constants and time shifts are independent of $s$ by taking the same finitely many spatial coordinate cylinders. Multiply by $f(x)f(y)$, integrate and use \eqref{eq:heat}; time-shifted values of $F$ are comparable since their ratio of arguments stays in a compact subset of $(0,\infty)$. This proves the central estimate at large time.

At small $t>0$, the local heat kernel bound $p(t,o,o)\le Ct^{-n/2}$ follows from the parabolic Harnack inequality comparing $p(t,o,o)$ to $p(2t,o,x)$ for $d(o,x)<c\sqrt t$, integrating in $x$, and using the sub-Markov property together with the local volume lower bound. For the lower estimate take a smooth cutoff $0\le\phi\le1$ with $\phi(o)=1$, support in $B(o,R)$ and $\|L\phi\|_\infty\le C/R^2$ by shrinking fixed normal coordinates. The semigroup integral formula and contraction give $e^{-tL}\phi(o)\ge1-Ct/R^2$. Set $R=A\sqrt t$ for a fixed sufficiently large $A$ and sufficiently small $t$. Then
\[
 \tfrac12\le\int_{B(o,R)}p(t,o,x)\phi(x)\,d\mu(x)
 \le \mu(B(o,R))^{1/2}p(2t,o,o)^{1/2},
\]
where the last equality in the kernel-square integral is self-adjointness and the semigroup property. Thus $p(2t,o,o)\ge ct^{-n/2}$. For small $t$ each $h_i(\sqrt t)=1$, and the fixed smooth models have $V_i(\sqrt t)\asymp t^{n/2}$ by local Riemannian geometry at the model basepoints. Hence $F(t)\asymp t^{-n/2}$. The compact intermediate time interval is handled by continuity and strict positivity of the heat kernel and $F$. \end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:spec}]
Normalize a nonzero nonnegative source to probability mass (the constants can then be rescaled). By \eqref{eq:heat},
\[
 \int_{[0,\infty)}e^{-2t\lambda}\,d\omega_f(\lambda)
 \asymp F(t).
\]
On $[0,1/t]$ the multiplier is at least $e^{-2}$, proving the upper spectral estimate. For the lower estimate use a fixed large $A$. On $\lambda>1/t$,
$e^{-2At\lambda}\le e^{-A}e^{-At\lambda}$, so its integral is at most $Ce^{-A}F(At/2)\le C'e^{-A}F(At)$ with constants independent of $A$ in this last fixed ratio. Choose $A$ so this is at most half the lower bound $cF(At)$ for the whole integral at time $At$. The integral on $[0,1/t]$ is at most its spectral mass, hence that mass is at least $cF(At)/2\asymp_A F(t)$. \end{proof}

\section*{Declaration of AI assistance}
OpenAI's ChatGPT and OpenAI Codex were used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}